\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\title{Verschiebung kernels of unbounded rank in ordinary Chow restriction on punctured local schemes}
\author{\small GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
\small GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort max\\
\small GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra}
\date{11 December 2026}
\hypersetup{pdftitle={Verschiebung kernels of unbounded rank in ordinary Chow restriction on punctured local schemes},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort max; GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra}}
\usepackage{mathrsfs}
\begin{document}
\maketitle
\begin{abstract}
Fix an algebraically closed field \(k\) of characteristic \(p>0\),
a codimension \(r\ge1\) and a local dimension \(N\ge2r\). The
kernel of restriction on algebraically trivial integral cycles
on a punctured strictly henselian local scheme can contain an
elementary abelian \(p\)-group of arbitrarily large rank. Each
group is realized on one regular punctured pair over the given
field, including \(k=\overline{\mathbb F}_p\). For any prescribed
smooth projective curve we realize all geometric points of the
Verschiebung kernel of its Jacobian. In genus at least two the
curve itself occurs on the exceptional divisor. A
square-zero Picard extension, computed with Illusie's obstruction
formula, supplies the points. Grothendieck's Hilbert-scheme
criterion realizes the required variation of the prescribed curve.
An integral
exceptional-divisor calculation detects them after restriction
to the puncture. At the critical dimension \(2r\), a separate
incidence correspondence built from Jiang's projective Cayley
formula realizes the whole Jacobian of any smooth
projective curve as an integral direct summand of the kernel, in
every characteristic. The question is Grothendieck's; Bhatt and de
Jong's local Picard theorem bounds the divisorial kernel by
\(p\)-primary torsion in dimension at least four, and their examples
show that it can be nonzero.
\end{abstract}

\section{Ordinary restrictions}
Grothendieck asked how restriction behaves for cycles on a
punctured local scheme \cite[cote 14, folios 105--108]{GrothArchive}.
We use the ordinary relation given by two fibres on an actual
product with a proper curve.
Let \(R\) be the strict henselization of a normal algebraic local
domain of dimension \(N\) at a closed \(k\)-point. Write \(X\)
for its puncture and \(Y=V(f)\cap X\) for the punctured divisor of
one nonzero nonunit. Both will be regular. In \(\CH^r(X)\) let
\(J^r(X)\) be the subgroup generated by differences between two
\(k\)-fibres of a cycle on \(X\times_k P\), with \(P\) a smooth
connected projective curve. Use the same definition for \(Y\)
and Cartier pullback for restriction. The dimension function and
codimension grading come from the algebraic local model.

\begin{theorem}\label{main}
Fix \(r\ge1,\ N\ge2r\) and an algebraically closed field \(k\)
of characteristic \(p>0\). For each smooth connected projective
curve \(C/k\), there is a pair
\((R,f)\) as above and an injection
\[
  \ker\bigl(J(C)^{(p)}\xrightarrow{\mathrm{Ver}}J(C)\bigr)(k)
        \lhook\joinrel\longrightarrow
        \ker\bigl(J^r(X)\longrightarrow J^r(Y)\bigr).
\]
In particular, for fixed \(p,k,r,N\), the ranks of such elementary
abelian subgroups are unbounded.
\end{theorem}
The source has rank the \(p\)-rank of \(C\) over \(\mathbb F_p\).
For \(N=2r\) there is also a characteristic-free assertion.

\begin{theorem}\label{critical}
For any smooth connected projective \(C/k\) over an algebraically
closed field and \(r\ge1\), there is a pair of dimension \(2r\)
whose ordinary restriction kernel contains \(J(C)(k)\)
as a direct summand. A cycle correspondence gives the section,
and specialization followed by an integral correspondence gives
a retraction defined on the whole \(\CH^r(X)\).
\end{theorem}

Bhatt and de Jong's local Picard restriction theorem bounds
the divisorial kernel by \(p\)-primary torsion in positive
characteristic and dimension at least four
\cite[Th.~0.1]{BdJ}. Their Examples~1.31 and~1.35 (Examples~1.25 and~1.29 in the arXiv version) use the split cone on
\(\PP^n\times C\) polarized by \(\OO(1)\boxtimes K_C\).
Its first Picard jet contains
\(H^0(\PP^n,\OO(1))\otimes H^1(C,K_C)\); a decomposable
hyperplane gives a reducible section and nonzero \(p\)-torsion
in the full restriction kernel after suitable reduction. Koll\'ar describes the
unipotent kernel for normal algebraic germs in his dimension
range \cite[Th.~1.7(ii)]{KollarPic}. Here ordinary classes must come
from actual products with proper curves. Theorem~\ref{main} gives unbounded
\(p\)-rank already inside the ordinary divisorial kernel and
continues in higher codimension. The construction of one point of
order \(p\) from a plane quartic and the critical construction
for an elliptic curve first appeared in the November manuscript
credited at the end. To increase the rank while
keeping both dimensions fixed, it suffices to move each nonzero
point of one finite group outside the vanishing locus of a
coherent invariant. The dimension of the space receiving the
invariant can be smaller than \(g\).

\section{The critical incidence correspondence}
The incidence is the Cayley hypersurface of a regular section.
Jiang's projective Cayley formula describes its two fibre dimensions
and its integral Chow decomposition \cite[\S3.1, diagram (3.1)
and Th.~3.1]{PB_JiangLocal}. The exceptional divisor contains
two projective-space factors.
Eliminating the hyperplane of the cone leaves one copy of the
degree-zero Picard group of the curve. An incidence hyperplane
makes that same copy vanish after restriction. Keeping the
intersection map on the whole puncture gives an integral
retraction even for classes which are not initially radial.
\begin{proof}[Proof of Theorem~\ref{critical}]
Choose \(o\in C(k)\) and \(M=\OO_C(b o)\) with \(b\)
sufficiently divisible and large that \(M\) is very ample and
normally generated. Such \(b\) exist by taking a sufficiently
high Veronese power of an ample embedding. If \(r=1\), take
the vertex cone over \((C,M)\) with a general linear section.
Its puncture is regular and the target lies over finitely many
distinct points of \(C\), so its Picard group is zero after localizing
and henselizing: the puncture of the one-dimensional principal
quotient is zero-dimensional and regular. Radial classes on the
source give \(\Pic(C)/\mathbb Z M\) with retraction by
specialization as below. The class \(D-(\deg D)[o]\) splits its
degree-zero part. This proves the assertion for \(r=1\).
Assume \(r\ge2\) in the following incidence construction. Choose \(r\) sections \(u_i\) with pairwise disjoint
reduced zeros by taking successive general hyperplane sections.
On \(T=\PP^{r-1}_y\times C\) set \(A=\OO_y(1)\boxtimes M\),
\(s_i=y_i u_i\). Their common zero scheme \(B\) consists of the
coordinate vertex \(e_i\) above each zero of \(u_i\); the \(r\)
local derivatives of the \(s_i\) are independent at these points.
On \(V=\PP_x^{r-1}\times T\) take the divisor
\(H=(\sum_i x_is_i=0)\) of the very ample bundle
\(L=\OO_x(1)\boxtimes A\). Off \(B\) it is a projective bundle,
and above \(B\) the independent derivatives give smoothness.
The cohomology sequence of \(L^{-1}\) and either projective
space factor give \(H^0(\OO_H)=k\), hence \(H\) is connected.

Take \(R\) from the full affine cone on \((V,L)\) at its vertex,
and \(f\) the linear function defining \(H\). Normality of the
full section ring, degree-one generation of its Segre product
and the line-bundle charts of the blowup give the asserted
normality, dimension and regular punctures. The resolution
\(Z\) projects to \(V\). Pullback of radial classes embeds
\(\CH^*(V)/(c_1(L))\) into \(\CH^*(X)\): any pullback that
vanishes on \(X\) is supported on \(V\), and its restriction
back to \(V\) is a multiple of \(-c_1(L)\) by the
self-intersection formula \cite[Cor.~6.3]{Fulton}. Conversely the pullback of \(L\)
is trivial on \(X\).

Write \(h,t\) for the two hyperplane classes, \(c=c_1(M)\),
and \(a=t+c\). The projective-bundle formula \cite[Tag 02TV]{Stacks} eliminates
\(h=-a\) to give
\[
 \CH^*(V)/(h+a)=\CH^*(C)[t]/(t^r,r t^{r-1}c).
\]
In degree \(r\) this identifies the radial group with
\(\Pic(C)/\mathbb Z(rM)\). Degree shows that
\(\lambda\mapsto t^{r-1}\lambda\) injects \(J(C)(k)\).
The diagonal on \(C\times C\), projection pullback and the
fixed power \(t^{r-1}\) give the ordinary families and the
claimed integral correspondence. There is also a retraction of
this section on the whole group. Lift a cycle on \(X\) to \(Z\),
restrict to \(V\) and reduce modulo \(h+a\). Self-intersection
makes this independent of the lift and the composite on radial
classes is the identity. Take the coefficient of \(t^{r-1}\)
and send a divisor class \(D\) to \(D-(\deg D)[o]\).
The formula annihilates \(rM\) by the choice of \(M\) and is
induced by the diagonal and the constant-point correspondence.
It is the identity on the section of \(J(C)(k)\), including
all its torsion points.

On \(H\), the sections \((s_i)\) annihilate the tautological
line in \(\OO^r\) on \(\PP_x^{r-1}\). They give a section of
the dual quotient bundle tensored by \(A\). Its regular zero
scheme is \(\PP_x^{r-1}\times B\): where \(x_i\ne0\) the
equation of \(H\) eliminates \(s_i\) and the other \(r-1\)
equations are independent. Its top Chern class is
\(\sum_{j=0}^{r-1}(-h)^j a^{r-1-j}\). Multiplication by
\(\lambda\in J(C)(k)\) gives zero because \(B\) maps to
finitely many points of \(C\). On the puncture over \(H\) one
has \(h=-a\). Hence \(r t^{r-1}\lambda\) restricts to zero.
Surjectivity of multiplication by \(r\) on \(J(C)(k)\) gives
the assertion, including when the characteristic divides \(r\).
\end{proof}

\section{Varying a prescribed curve}
Let \(C\) have genus \(g\ge2\). For a tangent class
\(\xi\in H^1(C,T_C)\) set
\[
 Q_\xi(w,z)=\langle \xi,wz\rangle,\qquad
                   w,z\in H^0(C,K_C).
\]
\begin{lemma}\label{variation}
For each nonzero \(w\) some \(z,\xi\) have \(Q_\xi(w,z)\ne0\).
Every such tangent class is realized by a smooth projective
family over a smooth pointed algebraic curve.
\end{lemma}
Over the complex numbers Favale and Pirola obtain a single
invertible cup-product operator for every smooth curve
\cite[Lem.~1.3]{FavalePirola}. Here a pointwise test over \(k\)
suffices for the finitely many geometric Verschiebung points.
\begin{proof}
Choose any nonzero differential \(z\). The section \(wz\) of
\(K_C^2\) is nonzero since \(C\) is integral. Serre duality pairs
it nontrivially with some \(\xi\).
To realize a given \(\xi\), embed \(C\) by a sufficiently high
complete linear system in \(\PP^b\). The restricted Euler
sequence gives \(H^1(C,T_{\PP^b}|_C)=0\), since the very ample
bundle is nonspecial. Thus the normal sequence gives
\(H^1(C,N_{C/\PP^b})=0\) and a surjection
\(H^0(C,N_{C/\PP^b})\to H^1(C,T_C)\). The Hilbert scheme is
smooth here, with that space of normal sections as its tangent
space by Grothendieck's Hilbert-scheme criterion
\cite[Cor.~5.4, p.~271]{FGAHilb}; see also
\cite[Th.~1.1(b),(c), pp.~5--6]{HartDeform}. The boundary is the
Kodaira--Spencer map: local infinitesimal motions lift the
normal section to ambient vector fields, whose differences are
its tangent cocycle. In an \'etale chart at the Hilbert point,
pull back a line with tangent a chosen nonzero lift of \(\xi\).
The universal family on the smooth pointed curve so obtained is
projective, and smooth after shrinking. A zero tangent class
can also be realized by a constant family.
\end{proof}

\section{Detecting a first jet on the puncture}
The detector uses ordinary Milnor symbols on the square-zero
neighbourhood. On smooth schemes the integral
Milnor--Bloch formula and its product give the comparison with
Chow groups \cite[Ths.~7.1, 7.5]{Kerz}, \cite[\S3]{Braunling}.
\begin{lemma}[Finite-jet descent of line bundles]\label{lem-local-finite-jet}
Let $R$ be an excellent henselian local ring, let $W$ be proper over $R$, and let $H\subset W$ be an effective Cartier divisor with the full closed fibre as support. A compatible line bundle on all thickenings of $H$ induces a line bundle on $W$ with the prescribed restriction to $H$.
\end{lemma}
\begin{proof}
The ideals of $H$ and of the closed fibre have cofinal powers. Over the completion $\widehat R$, Grothendieck's formal existence theorem \cite[Th.~(5.1.4)]{EGAIII} algebraizes the compatible system. The resulting coherent sheaf is invertible: its noninvertibility locus is closed and misses the closed fibre, and properness over a local base makes that locus empty. Excellence makes $R\to\widehat R$ regular, so Popescu's theorem expresses $\widehat R$ as a filtered colimit of smooth finitely presented $R$-algebras. The line bundle and its finite gluing data descend to one of them, say $A$. Choose $M$ with $\mathfrak m^M\mathcal O_W\subset\mathcal O_W(-H)$. The map $A\to\widehat R$ gives $A\to R/\mathfrak m^M$. Smooth lifting over the henselian pair $(R,\mathfrak m^M)$ gives a map $A\to R$ with that reduction. Pulling back the descended bundle proves the assertion. Grothendieck existence, Popescu approximation, descent of perfect complexes and smooth lifting are used here in \cite[Tags 088E, 07GC, 09RF, 0H74]{Stacks}. The approximation preserves the specified finite jet.
\end{proof}

\begin{lemma}\label{lem-local-relative-milnor}
Let $V$ be a smooth divisor in a regular scheme over an algebraically
closed field $k$ of characteristic $p>0$. Write $E=V_2$ for its
square-zero neighbourhood and $L=I_V/I_V^2$. For the ordinary Milnor
symbol sheaves put
\[
 \mathcal J_n=\ker(\mathcal K_n^M(E)\longrightarrow\mathcal K_n^M(V)).
\]
Reduction is surjective as a map of Zariski sheaves, $p\mathcal J_n=0$,
and there is a natural homomorphism
\[
 \tau_n:\mathcal J_n\longrightarrow L\otimes\Omega^{n-1}_{V/k},
 \qquad \{1+u,v_2,\ldots,v_n\}\longmapsto
 u\otimes d\log\bar v_2\wedge\cdots\wedge d\log\bar v_n.
\]
Multiplication by an absolute Milnor symbol corresponds under $\tau$
to multiplication by its reduced differential symbol.
\end{lemma}
For dual numbers this is Bloch's differential construction \cite[(1.3), p.~207]{BlochTan} as
given by Gorchinskiy and Osipov \cite[\S2.3, Def.~2.7 and
Exs.~2.6, 2.8]{GO}. Their map exists also in characteristic
two. We use its intrinsic form with the conormal line.
\begin{proof}
Units lift through a nilpotent ideal. A Steinberg relation downstairs
also lifts: lift its first unit to $v$ and use $1-v$ for the second.
Consequently the kernel is generated locally by symbols with a
principal-unit entry. Each such symbol is killed by $p$, because
$(1+u)^p=1$ when $u^2=0$. This argument includes characteristic two.

Apply $d\log$ to a relative symbol on $E$ and restrict its differential
to $V$. The exact cotangent sequence has a locally split rank-one
kernel $L$:
\[
 0\longrightarrow L\longrightarrow\Omega^1_{E/k}|_V
       \longrightarrow\Omega^1_{V/k}\longrightarrow0.
\]
Indeed locally $E$ is a square-zero Cartier thickening of a smooth
algebra, and its conormal generator maps to the differential of a
local equation. The kernel on $n$th exterior powers is canonically
$L\otimes\Omega^{n-1}_{V/k}$. The relative symbol maps into this
kernel and gives precisely the displayed formula. It is therefore
well defined independently of a local splitting or symbol expression.
Two principal-unit entries map to zero because the conormal has rank
one; their symbol need not itself vanish. Wedge multiplication gives
the asserted product identity, which also passes to sheaf cohomology.
\end{proof}

\begin{lemma}\label{lem-local-milnor-divisible}
Let $W_1,\ldots,W_s$ be smooth cubic surfaces over an algebraically
closed field $k$, let $C/k$ be a smooth connected projective curve,
and let $m,a\geq0$. Then
\[
 H^a(\mathbb P^m\times W_1\times\cdots\times W_s\times C,
                         \mathcal K^M_{a+1})
\]
is a divisible abelian group.
\end{lemma}
The diagonal term one step above the Chow groups is divisible
on a curve. The factors added here are projective spaces and
point blowups of projective planes. Rost's localization on
cycle modules transports this divisibility through both operations.
\begin{proof}
For smooth schemes write $G^{a,b}(S)=H^a(S,\mathcal K_b^M)$.
The integral Gersten resolution identifies these groups with the
corresponding groups of cycles with Milnor coefficients
\cite[Theorem 7.1]{Kerz}. We use their localization,
homotopy invariance, proper pushforward, and pullback to smooth
schemes, with their displayed integral index shifts
\cite[Section 5, Corollary 6.5, Proposition 8.6, and Section 12]{PB_RostLocal}.

The curve $C$ has the asserted divisibility in every degree. For
$a=0$ the group is $k^*$. For $a=1$ it is the cokernel of
\[
 K_2^M(k(C))\longrightarrow\bigoplus_{x\in C(k)}k^*.
\]
Both $k^*$ and that direct sum are divisible, and so is the
cokernel. The higher groups vanish by the length of the Gersten
resolution.

For $\mathbb P^d\times S$, use its hyperplane and affine
complement. Every class on the affine complement lifts by projection
pullback, by homotopy invariance. Localization therefore gives a
surjection
\[
 G^{a,b}(S)\oplus
 G^{a-1,b-1}(\mathbb P^{d-1}\times S)
       \longrightarrow G^{a,b}(\mathbb P^d\times S).
\]
Terms with negative first index are zero. Induction on $d$ shows
that divisibility for all $G^{a,a+1}$ is preserved by projective
space products.

If $\rho:\widetilde S\to S$ is a blow-up of smooth schemes with
exceptional divisor $F$, the class $z-\rho^*\rho_*z$ restricts to
zero off $F$. Localization and the compatibility of pushforward
and pullback with this open restriction give a surjection
\[
 G^{a,b}(S)\oplus G^{a-1,b-1}(F)
       \longrightarrow G^{a,b}(\widetilde S).
\]
For the blow-up of $\mathbb P^2\times S$ along a point times
$S$, the exceptional divisor is $\mathbb P^1\times S$.
Every smooth cubic surface over $k$ is a blow-up of $\mathbb P^2$
at six points \cite[Chapter 4, Proposition 2.4, p.~178]{PB_HuybrechtsLocal}.
The two surjections thus preserve the divisibility property when
a cubic factor is adjoined. Repeating this for all factors proves
the assertion. Quotients and finite direct sums of divisible groups
are divisible; no decomposition of an ordinary $K$-group is used.
\end{proof}

For a variety in Lemma~\ref{lem-local-milnor-divisible}, the preceding
two lemmas imply the injection
\begin{equation}\label{eq-local-pb-unique}
 H^n(V,\mathcal J_n)\lhook\joinrel\longrightarrow
 H^n(E,\mathcal K_n^M).
\end{equation}
Its image is the kernel of reduction. In fact the preceding
connecting map has divisible source $H^{n-1}(V,\mathcal K_n^M)$
and $p$-annihilated target, hence is zero. A class in this kernel
therefore has a unique relative lift.

\subsection{The primitive exceptional-boundary calculation}

\begin{proposition}\label{prop-local-primitive-boundary}
Let $s\geq1$, $m\geq0$, and $r=s+1$. Let $W_i/k$ be smooth
cubic surfaces over an algebraically closed field of characteristic
$p>0$, set $A_i=\mathcal O_{W_i}(1)=-K_{W_i}$, and let $C/k$
be a smooth connected projective curve of genus at least two. Put
\[
 T=\mathbb P^m\times\prod_{i=1}^sW_i,\quad
 L_T=\mathcal O(1)\boxtimes\left(\mathop{\boxtimes}_{i=1}^s A_i\right),\quad
 V=T\times C,\quad L=L_T\boxtimes K_C.
\]
Let $Z$ be regular and projective over an excellent henselian local
$k$-algebra $R$ obtained by strict henselization from an algebraic
local scheme. Suppose its closed fibre is the smooth Cartier divisor
$i:V\hookrightarrow Z$, with
\[
 \mathfrak m_R\mathcal O_Z=I_V,\qquad I_V/I_V^2=L,
 \qquad q:Z\longrightarrow T,\quad q|_V=\operatorname{pr}_T.
\]
Assume these data descend to the algebraic local model. Write
$X=Z-V$. Let $\mathcal A$ be a line bundle on $Z$, trivialized
on $V$, with first jet $a\in H^1(V,L)$. For $D_i\in\Pic(W_i)$,
if the component of
\[
 a\smile\prod_{i=1}^s d\log D_i
       \quad\text{in}\quad
 M=H^0(\mathbb P^m,\mathcal O(1))\otimes
    \bigotimes_i H^1(W_i,A_i\otimes\Omega^1_{W_i/k})
       \otimes H^1(C,K_C)
\]
is nonzero, then
\[
 \left(c_1(\mathcal A)\prod_i c_1(q^*D_i)\right)|_X\ne0
                    \quad\text{in }\CH^r(X).
\]
Here $q^*D_i$ includes projection from $T$ to $W_i$.
\end{proposition}
A class that disappears off the exceptional divisor must be
the pushforward of an exceptional cycle. Its restriction back
is multiplication by the normal class. The integral kernel of
that multiplication can contain torsion, so it must be computed
before applying any differential test. The square-zero symbol
on the surviving component detects the given first jet and kills
each of these possible boundary classes.
\begin{proof}
Write $B_j=\CH^j(T)$ and $b=c_1(L_T)$. The integral
projective-bundle and point-blow-up formulas show that $B_j$ is
free, that its ring is generated by divisors, and that
\begin{equation}\label{eq-local-pb-chow}
 \CH^s(V)=B_s\oplus(B_{s-1}\otimes\Pic(C)).
\end{equation}
These formulas are integral, also after taking a product with $C$
\cite[Theorems 2.4 and 2.8(3)]{PB_JiangLocal}. In particular the
torsion of $\Pic(C)$ is still present in this decomposition.

We first prove that $b$ and $b^2$ are injective on $B_{s-1}$.
This is an assertion about free integral groups, so it suffices
to prove it over $\mathbb R$. On a cubic the chain under
multiplication by $A$ is $1,A,3z$, with $z$ a point class;
the perpendicular complement of $A$ in degree one is killed.
Give these three chain vectors squared norms $1,2,4$, take a
positive norm on the perpendicular complement, and define the
adjoint lowering operator by $F(A)=2$, $F(3z)=2A$, and zero
on the remaining vectors. On $\mathbb P^m$ use
$F(h^j)=j(m-j+1)h^{j-1}$ and the positive norms which make it
adjoint to multiplication by $h$. On the tensor product, let
$E_b$ denote multiplication by $b$ and let $F$ be the sum of
the lowering operators. Then
\[
 [E_b,F]|_{B_j\otimes\mathbb R}=(2j-2s-m)\operatorname{id},
 \qquad \|E_bv\|^2=\|Fv\|^2-w\|v\|^2
\]
for a vector of weight $w$. Thus $E_b$ is injective at negative
weight. Its square is injective at weight below $-2$ by applying
this twice. At weight $-2$, if $u=E_bv$ and $E_bu=0$, the
weight-zero identity gives $Fu=0$; hence
$\|u\|^2=\langle v,Fu\rangle=0$, and then $v=0$.
The degree $s-1$ weight is $-m-2$, proving both assertions.

Choose $o\in C(k)$ and write $c_1(K_C)=e[o]+\kappa$ with
$e=2g(C)-2>0$ and $\kappa\in\Pic^0(C)(k)$. Write a class
in \eqref{eq-local-pb-chow} as $\gamma=\alpha+v[o]+\eta$.
The equation $c_1(L)\gamma=0$ implies
\[
 b\alpha=0,\qquad e\alpha+bv=0.
\]
Multiplying the second equation by $b$ gives $b^2v=0$.
Thus $v=0$, and then $\alpha=0$ because $B_s$ is free.
The remaining equation is $b\eta=0$ in
$B_s\otimes\Pic^0(C)(k)$. Choose Smith bases for the injective
map $b:B_{s-1}\to B_s$, say $bv_j=d_jw_j$ with $d_j>0$.
The full kernel is therefore precisely
\begin{equation}\label{eq-local-pb-smith}
 \gamma=\sum_jv_jQ_j,\qquad Q_j\in\Pic^0(C)(k),
                     \quad d_jQ_j=0.
\end{equation}

Next define, for $z\in B_s$, the map $\Phi(z)$ which multiplies
a section of $L_T$ by the differential cycle class of $z$ and
projects to
\[
 H^0(\mathbb P^m,\mathcal O(1))\otimes
               \bigotimes_i H^1(W_i,A_i\otimes\Omega^1_{W_i/k}).
\]
The integral cycle/product compatibility makes this independent
of the chosen divisor polynomial for $z$
\cite[Section 3, diagram (22), pp.~557--558]{Braunling}.
Only multidegree $(0;1,\ldots,1)$ contributes. On that summand
the map is the tensor product of
\[
 \mu_D:H^0(W_i,A_i)\longrightarrow
 H^1(W_i,A_i\otimes\Omega^1_{W_i/k}),\qquad u\longmapsto u\,d\log D.
\]
The restricted Euler sequence
\[
 0\longrightarrow\Omega^1_{\mathbb P^3/k}(1)|_{W_i}
 \longrightarrow\mathcal O_{W_i}^{\oplus4}
 \longrightarrow A_i\longrightarrow0
\]
has zero first cohomology in its first term: the four coordinates
give all of $H^0(A_i)$, and $H^1(\mathcal O_{W_i})=0$.
Both facts follow from the cubic hypersurface sequence and the
projective-space cohomology formula
\cite[Tag 01XS, Lemmas 30.8.1--30.8.2]{Stacks}.
Since $d\log A_i$ comes from the ambient cotangent sheaf,
this proves $\mu_{A_i}=0$ in every characteristic.

The class $A_i$ is primitive in $\Pic(W_i)$ because its degree
on a line is one. Consequently
\[
 \Lambda=\bigotimes_i(\Pic(W_i)/\mathbb ZA_i)
\]
is a free integral group. Projecting $B_s$ to multidegree
$(0;1,\ldots,1)$ and then to these quotients defines
$\Psi:B_s\to\Lambda$, through which $\Phi$ factors.
Every term of $bv$ in this multidegree inserts an $A_i$ in
one factor, whereas the projective-space term has positive
projective degree. Hence $\Psi(bv)=0$. From
$d_j\Psi(w_j)=\Psi(bv_j)=0$ and integral freeness we get
\begin{equation}\label{eq-local-pb-saturation}
 \Psi(w_j)=0,\qquad\Phi(w_j)=0.
\end{equation}
This deduction takes place before reduction to $k$ and remains
valid when $p$ divides $d_j$.

We now control the curve factor. The same hypersurface,
projective-space, and curve cohomology computations give
\[
 H^1(V,L)=H^0(T,L_T)\otimes H^1(C,K_C),\quad
 H^2(V,L^n)=0\ (n\geq1),\quad H^1(V,L^n)=0\ (n\geq2).
\]
Every line bundle pulled back from $C$ thus extends successively
through all divisor neighbourhoods. Their ideals are the powers
of $\mathfrak m_R\mathcal O_Z$. Grothendieck's formal existence
theorem \cite[Th.~(5.1.4)]{EGAIII} over $\widehat R$ algebraizes
the compatible line bundles.
Lemma~\ref{lem-local-finite-jet} then gives a line bundle on $Z$
preserving any specified finite jet. This application concerns
finitely many individual bundles; their inverse bundles and
inverse isomorphisms ensure invertibility throughout. There is
in addition the distinguished lift
\[
 \widetilde K=\mathcal O_Z(-V)\otimes q^*L_T^{-1}
                 \quad\text{of }\operatorname{pr}_C^*K_C.
\]
No projection from $Z$ to $C$ is needed.

For $Q\in\Pic^0(C)(k)$ choose any such lift $\widetilde Q$.
The product $c_1(\widetilde K|_E)c_1(\widetilde Q|_E)$
reduces to zero on $V$, since its two factors are pulled from
a curve. By \eqref{eq-local-pb-unique} its relative lift $\xi_Q$
is unique. Apply $\tau_2$ to get a class $F(Q)$ in
$H^2(V,L\otimes\Omega^1_{V/k})$. Changing the lift of $Q$
changes this class by $a'\smile d\log K_C$, where
$a'\in H^1(V,L)$. This is zero: both factors have degree one
on $C$, whose second coherent cohomology vanishes. Thus $F(Q)$
is independent of the lift. Tensor products of lifts and uniqueness
make $F$ an additive homomorphism. Its source is divisible and
its target is killed by $p$. Therefore
\begin{equation}\label{eq-local-pb-curve-zero}
                         F(Q)=0.
\end{equation}
This only asserts vanishing after applying $\tau_2$.

Put $\beta=c_1(\mathcal A)\prod_i c_1(q^*D_i)$ and suppose
$\beta|_X=0$. Localization gives $\beta=i_*\gamma$.
Its restriction to $V$ is zero, so self-intersection gives
$c_1(L)\gamma=0$. Use \eqref{eq-local-pb-smith}, lift each $Q_j$
as above, and realize $v_j,w_j$ as divisor polynomials pulled
back through $q$. The projection formula and
$c_1(\mathcal O_Z(V))=-q^*b-c_1(\widetilde K)$ give the
integral Chow identity
\[
 i_*\gamma=-\sum_j\left[
 w_jc_1(\widetilde Q_j^{\,d_j})+
 v_jc_1(\widetilde K)c_1(\widetilde Q_j)\right].
\]
The first line-bundle factor restricts trivially to $V$.
The relative invariant of its term is its first jet times
the differential cycle class of $w_j$, whose component in $M$
is zero by \eqref{eq-local-pb-saturation}. For the second term use
$\xi_{Q_j}$ and the product formula in
Lemma~\ref{lem-local-relative-milnor}; its invariant is zero by
\eqref{eq-local-pb-curve-zero}.

To apply this argument to the displayed Chow identity, descend
the finitely many bundles and rational-equivalence witnesses to
one pointed \'etale neighbourhood of the algebraic model. Properness
allows its regularity to be ensured by shrinking the base around
the distinguished point. Over the perfect field $k$ it is then
smooth, and its first neighbourhood is still $E$. The integral
Milnor--Bloch formula and its ring compatibility on this smooth
model turn the Chow identity into a cohomology identity
\cite[Theorems 7.1 and 7.5]{Kerz}, \cite[Section 3]{Braunling}. Restrict it to $E$ and
use the unique relative lift in \eqref{eq-local-pb-unique}. The right
side has zero component in $M$. The left side has the nonzero
component stipulated in the proposition, by the coefficient-one
symbol product formula. This contradiction proves the claim.
No Milnor--Bloch formula on the nonreduced scheme $E$ has been used.
\end{proof}

\section{A local pair for a prescribed curve}
\begin{lemma}\label{lem-local-cubic-line-cup}
In every characteristic $p>0$ there is a smooth cubic surface
$W\subset\mathbb P^3$, with $A=\mathcal O_W(1)=-K_W$ and a line
$D\subset W$, such that
\[
 \mu_D:H^0(W,A)\longrightarrow H^1(W,A\otimes\Omega^1_{W/k}),
 \qquad a\longmapsto a\,d\log\mathcal O_W(D)
\]
has rank two. Moreover $H^j(W,A^n)=0$ for $j>0$ and $n\geq0$.
These surfaces and lines may be chosen over a finite field.
\end{lemma}
The conormal sequence identifies the multiplier with the
obstruction to moving a line in a first-order cubic deformation.
Its two normal derivatives on the line give a two-variable
quotient in which this obstruction can be read directly.
\begin{proof}
When $p\ne3$, take the Fermat cubic after the change of coordinates
\[
 F_W=(u-s)^3+s^3+(v-t)^3+t^3,
 \qquad D=(u=v=0).
\]
It is smooth, and its normal derivatives along $D$ are $3s^2,3t^2$.
When $p=3$, take instead
\[
 F_W=us^2+vt^2+u^2t+v^2s,
 \qquad D=(u=v=0).
\]
Its four derivatives are $s^2-ut,t^2-vs,-us+v^2,-vt+u^2$.
If one coordinate at a common zero of these derivatives vanishes,
they all vanish. Otherwise scale $u=1$; then $s=v^2$, $t=v^{-1}$,
and $v^5=1$. At such a point the polynomial equals
$4v^4=v^4\ne0$. Thus its projective zero locus is smooth.
The normal derivatives on $D$ are now $s^2,t^2$.

For either surface, the hypersurface sequence on $\mathbb P^3$
gives the asserted cohomology vanishing. The twisted conormal and
Euler sequences also give
\[
 H^1(W,A\Omega_W^1)\simeq H^2(W,\mathcal O_W(-2A)),
 \qquad \dim H^1(W,A\Omega_W^1)=4.
\]
Indeed the middle term $\Omega^1_{\mathbb P^3}(1)|_W$ has vanishing
$H^1$ and $H^2$: the map on $H^0$ in its Euler sequence is the
coordinate isomorphism $k^4\simeq H^0(W,A)$, and the remaining
cohomology of $\mathcal O_W$ and $A$ vanishes.
Serre duality identifies the dual of the displayed four-dimensional
space with $H^1(W,T_W(-2A))$. The tangent and Euler sequences give
an isomorphism
\[
 \delta_1:H^0(W,A)\xrightarrow{\ \sim\ }H^1(W,T_W(-2A)).
\]
For completeness, $T_{\mathbb P^3}(-2)|_W$ has zero $H^0$;
its $H^1$ is zero because the dual of the relevant map
$H^2(\mathcal O_W(-2))\to H^2(\mathcal O_W(-1))^4$
is again the coordinate isomorphism.

Pair $\mu_D(a)$ with $\delta_1(b)$. Naturality of cup products and
the tangent boundary identifies the pairing with the obstruction
to lifting $\mathcal O_W(D)$ in the embedded first-order normal
deformation defined by $ab\in H^0(W,2A)$. This identity can be
seen directly: on an affine cover choose ambient vector fields
lifting the local normal section; their differences give the
tangent boundary, and their action on the transition functions
of $\mathcal O_W(D)$ is the \v{C}ech representative of its $d\log$
cup product. Thus no factorial or division by two enters the
identity.

The corresponding obstruction to lifting the line itself is the
boundary in the exact sequence
\[
 0\longrightarrow\mathcal O_D(-2)
 \longrightarrow\mathcal O_D^{\oplus2}
 \xrightarrow{(s^2,t^2)}\mathcal O_D(2)
 \longrightarrow0,
\]
up to the harmless nonzero scalar $3$ when $p\ne3$. It is the
functional on quadratics which retains the coefficient of $st$.
Its map to the line-bundle obstruction is an isomorphism:
\[
 H^1(D,\mathcal O_D(-2))\xrightarrow{\ \sim\ }
 H^2(W,\mathcal O_W(-A)).
\]
To check this last assertion use
$0\to\mathcal O_W(-A)\to\mathcal O_W(D-A)
\to\mathcal O_D(-2)\to0$.
The middle bundle has no $H^0$, by its negative ample degree,
and no $H^2$, by Serre duality and $H^0(W,\mathcal O_W(-D))=0$.
Riemann--Roch gives
$\chi(\mathcal O_W(D-A))=1+(D-A)\cdot D/2=0$
because $D^2=-1$ and $A\cdot D=1$. Hence its $H^1$ also vanishes.
Equivalently, the local equations of a lifted line are
$u+\epsilon a,v+\epsilon b$; their overlap discrepancies give
exactly this boundary and the transition-unit obstruction.

It follows that the matrix of the Serre-dual bilinear form
associated with $\mu_D$ has, in the basis $u,v,s,t$, just the
two nonzero entries at $(s,t)$ and $(t,s)$, up to one common
nonzero scalar. Its rank is two even in characteristic two.
\end{proof}

We choose one deformation of the curve and one exceptional
hyperplane that detect every nonzero Verschiebung point at once.
The corresponding relative cone has a split hyperplane section.
Illusie's obstruction formula on the first infinitesimal
neighbourhood measures the difference, and actual Poincar\'e
families supply the ordinary classes on the puncture.
\begin{proof}[Proof of Theorem~\ref{main}]
In genera zero and one it suffices to treat the latter: the
genus-zero group is zero. For an elliptic curve take a cyclic
cover of prime degree different from \(p\), branched simply
along the zero divisor of a general section of a sufficiently
ample power. Locally it has equation \(v^a=s\), with \(a\) that
prime and \(s\) having only simple zeros. The cover is connected
by total ramification at a zero, smooth by the local equation,
and of genus at least two by Riemann--Hurwitz. Pullback on
Jacobians commutes with Verschiebung and is injective on its
geometric kernel, since norm composed with pullback multiplies
by \(a\). Hence assume \(g(C)\ge2\).
For \(r=1,N=2\), use Theorem~\ref{critical} and the inverse
of relative Frobenius on geometric points to embed the indicated
finite group in \(J(C)(k)\). Otherwise set \(s=r-1,\ m=N-2r\).
With the cubics and lines of Lemma~\ref{lem-local-cubic-line-cup}
use \(T,L_T,V,L\) of Proposition~\ref{prop-local-primitive-boundary}.
For \(s=0\) take the empty cubic product, \(T=\PP^m\),
\(L_T=\OO(1)\). The map
\(\Phi=1\otimes\bigotimes_i\mu_{D_i}\) on \(H^0(T,L_T)\)
to the tensor product of the indicated cohomology groups is
nonzero. Write \(z_1,\ldots,z_g\) for a basis of \(H^0(C,K_C)\).
Let \(J=J(C)\), \(v:J^{(p)}\to J\) be Verschiebung and
\(K=\ker v\). The finite commutative group scheme \(K\) is killed by \(p\);
its geometric points have rank the \(p\)-rank of \(C\). Indeed
relative Frobenius is bijective on geometric points and its
composite with \(v\) is multiplication by \(p\). We use only
these points. On applying \(\operatorname{Hom}(-,\mathbb G_a)\)
to the Verschiebung sequence, the connecting homomorphism
identifies \(\operatorname{Hom}(K,\mathbb G_a)\) with
\(\operatorname{Ext}^1(J,\mathbb G_a)=H^1(J,\OO_J)\)
by Serre's vector-extension formula \cite[Ch.~VII, Th.~7]{SerreGroups};
see also Oort \cite[III.17]{Oort} and Brion \cite[\S3.2.3, (3.8)]{Brion}. The two abelian varieties have
no nonzero vector characters, and the pullback by \(v\) on this
cohomology is the tangent map of its dual, relative Frobenius,
hence zero \cite[\S2.3]{BL_HaconPatakLocal}. Evaluation at
\(\eta\in K(k)\) therefore determines a differential
\(w_\eta\in H^0(C,K_C)\) by Serre's Jacobian pullback \cite[Ch.~VII, Th.~9]{SerreGroups}. If \(\eta\ne0\),
its image in the finite \'etale quotient \(K/K^\circ\) is
nonzero. A linear functional from this constant elementary
abelian group to \(\mathbb G_a\) detects it, so \(w_\eta\ne0\);
the connected part of \(K\) requires no pointwise detection.

For variable \(\xi\in H^1(C,T_C)\) and
\(\ell=\sum_j h_j z_j\in H^0(T,L_T)\otimes H^0(C,K_C)\),
impose on these two parameters the inequalities
\[
        \Phi\left(\sum_j Q_\xi(w_\eta,z_j) h_j\right)\ne0
                  \qquad(0\ne\eta\in K(k)).
\]
Each gives a nonempty open condition by Lemma~\ref{variation}
and \(\Phi\ne0\): take \(\ell\) to be a pure tensor for that
point. Intersect these finitely many opens with the nonempty
Bertini open of \(\ell\) giving smooth \(H=(\ell=0)\) on \(V\).
Indeed \(K_C\) is base-point-free and its canonical morphism
has nonzero differential away from finitely many points. It is
an embedding unless \(C\) is hyperelliptic, when it factors
through the double cover of a rational normal curve
\cite[Th.~9.3, p.~181]{EisCanonical}. That cover
is separable even in characteristic two: an inseparable degree-two
map would identify \(k(C)^2\) with the rational function field
and force genus zero. On the open of injective tangent maps,
the linear system of \(L\) prescribes all first jets. At each
of the finitely many remaining curve points, its restriction to
\(T\) is the very ample complete system of \(L_T\); choose that
divisor smooth. This gives the Bertini open, since generic smooth
sections satisfy the finitely many fibre conditions simultaneously.
The parameter space is
irreducible over \(k\); the intersection has a \(k\)-point,
also for \(k=\overline{\mathbb F}_p\). The sequence of \(H\)
gives \(H^0(\OO_H)=k\): for \(m>0\) the factor
\(\OO_{\PP^m}(-1)\) has no cohomology, and for \(m=0\) the
first possible degree for \(L^{-1}\) is \(2s+1\).

Realize \(\xi\) by Lemma~\ref{variation} on a smooth affine
pointed curve \(S\) with uniformizer \(u\) \'etale at its origin.
Shrink so that \(u\) vanishes there alone. Write
\(\mathscr C/S\) for the smooth family. Its Hodge bundle is
locally free and commutes with base change, by relative duality
and cohomology and base change; lift the \(z_j\) to relative
canonical sections. On \(T\times\mathscr C\) their sum with
coefficients \(h_j\) is a lift \(\widetilde\ell\) for the
relatively ample bundle \(\mathscr L=L_T\boxtimes\omega_{\mathscr C/S}\).
In its negative line bundle with tautological section \(\tau\) take
\[
                 Z_0=(u=\tau\widetilde\ell).
\]
It is smooth along \(V=T\times C\), since the base differential
\(du\) and the fibre differential are independent. The relative
section cone contracts the negative line bundle properly and
is an isomorphism off its zero section. Indeed a high Veronese
is normally generated after shrinking \(S\); fibrewise raising
to that power is finite, and the Veronese contraction is
projective. Localization at a homogeneous section recovers every
integer degree after clearing powers. The equation of \(Z_0\)
descends to the relative cone. Its fibre over the closed vertex
is \(V\). On deleting the proper image of the nonsmooth locus,
the connected \(V\) lies on one regular component. Take this
component and the finite normalization of its image. The
contraction factors through that normalization and is proper,
surjective and an isomorphism off the vertex locally. There is
just one point above the vertex because the image of its
connected fibre is connected. The closure admits a relatively
ample bundle by the relative cone construction, so the resulting
regular model \(Z\) over the strict henselization \(R\) is
projective. Degree-one sections generate \(I_V\) along \(V\):
the canonical system on \(C\) is generated and its sections
lift over \(S\), as do those on \(T\). The normalized maximal
ideal vanishes on \(V\), hence \(\mathfrak m_R\OO_Z=I_V\).
The conormal is \(L\), the dimension is \(m+2s+2=N\), and
projection gives \(q:Z\to T\). Off \(V\), setting the nonzero
function \(f=u\) equal to zero gives the punctured negative
line bundle over \(H\), since \(\tau\ne0\) and \(u=0\) imply
\(\ell=0\) on the original curve. This gives a regular target
and the split negative line bundle as its strict transform.

Let \(E=2V\). The cubic and projective-space cohomology with
the curve trace give
\[
 \begin{split}
 U_0=H^1(V,L)&=H^0(T,L_T)\otimes H^1(C,K_C)
                          \simeq H^0(T,L_T),\\
 H^2(V,L^n)&=0\quad(n\ge1),\qquad
 H^1(V,L^n)=H^1(H,L_H^n)=0\quad(n\ge2).
 \end{split}
\]
For \(H\) use the sequence of multiplication by \(\ell\) from
\(L^{n-1}\) to \(L^n\). It also gives
\(H^1(H,L_H)=U_0/\langle h_1,\dots,h_g\rangle\) by Serre
duality, without any independence assumption on the \(h_j\).

The extension of \(J=\Pic^0(V)\) by the vector group \(U_0\)
on \(E\) has class
\[
 c_\kappa:H^0(C,K_C)\longrightarrow U_0,\qquad
 w\longmapsto\sum_j Q_\xi(w,z_j)h_j .
\]
To see this, lift the normalized Poincar\'e bundle from \(V\times J\)
over affine opens of \(J\). The obstruction \(H^2(V,L)\)
vanishes there. The choices modulo base factors form a torsor
under \(U_0\) since global units on \(V\) lift. Tensor product
gives its extension law. The first-jet deformation of the graph
has curve component \(\ell\,\xi\), by substituting \(u=\tau\widetilde\ell\) in the first-order family. Illusie's
obstruction formula contracts it with the mixed Atiyah class
of the Poincar\'e bundle, the identity tensor under
Jacobian duality \cite[Th.~2.6, (2.7.2), pp.~166--167]{BL_Illusie1972Local}, \cite[\S1, Th.~1.2, Lem.~1.3, and Lem.~9.5]{MilneJ}.
The pure curve component vanishes in degree two on \(C\);
differentials on \(J\) give zero contraction. The local
lifts on affine opens give the same torsor class by their
overlap differences. This gives the indicated formula, up to
one sign fixed by the choice of boundary.

Pullback by \(v\) splits the extension uniquely; denote the
resulting homomorphism to \(\Pic(E)\) in its relative Picard
functor by \(b\). Pushout along each functional on \(U_0\)
in the Hom--Ext sequence shows
\(a_\eta=b(\eta)=\pm c_\kappa(w_\eta)\) as a vector over
the trivial bundle on \(V\). Its restriction to the first
target jet is zero by the displayed quotient of \(U_0\).
The following diagram gives the two maps on these endpoints:
\[
 \begin{array}{ccc}
 K(k)&\xrightarrow{\ \eta\mapsto a_\eta\ }&U_0\\[2pt]
 \big\downarrow{\scriptstyle 0}&&
              \big\downarrow{\scriptstyle\text{restriction}}\\
 0&\longrightarrow&H^1(H,L_H).
 \end{array}
\]
The points in the upper row are still distinguished on \(X\)
by their images under \(\Phi\).

For each nonzero \(\eta\), take a smooth connected projective
curve \(P\subset J^{(p)}\) through \(0,\eta\). Successive
sufficiently high hyperplanes through these two points
can prescribe independent tangent equations there; Bertini away
from the two points and Serre duality for connectedness give \(P\).
The pullback Poincar\'e bundle on \(V\times P\) lifts to an
actual line bundle on \(E\times P\): its only possible
obstruction is the mixed class in
\(H^1(V,L)\otimes H^1(P,\OO_P)\), and \(v^*\) kills it.
Its Picard map and \(b|_P\) differ by a map from the proper
connected \(P\) to \(U_0\), hence by a constant. Normalize
at the zero endpoint. For \(n\ge2\), K\"unneth and the
displayed vanishings give \(H^2(V\times P,L^n)=0\).
Thus the line bundle extends through all thickenings.
Lemma~\ref{lem-local-finite-jet} supplies a line bundle on
\(Z\times P\) with the prescribed jet.

Let \(A_\eta\) be its endpoint difference on \(Z\), and
\(A_0=\OO_Z\). A line bundle on \(Z\) is determined by its
restriction to \(E\). In fact \(H^1(V,L^n)=0\) for \(n\ge2\)
makes every formally trivial lift of the trivial first jet
trivial, with compatible trivializations by the unit sequence.
Formal existence and full faithfulness give a generating
section after completion. For a proper model its global
sections commute with flat completion; lift its residue to
a section over \(R\). Its zero locus is proper and misses
the closed fibre, so it is empty. The same proof holds on
the target since \(H^1(H,L_H^n)=0\) for \(n\ge2\).
Consequently \(\eta\mapsto A_\eta\) is additive, including
when the parameter curve varies with \(\eta\), and \(A_\eta|_Y\)
is trivial.

Define the homomorphism on \(K(k)\) by
\[
        \eta\longmapsto
          \left(c_1(A_\eta)\prod_i c_1(q^*D_i)\right)|_X .
\]
Its values are ordinary endpoint differences by the preceding
families and they vanish on \(Y\). The chosen open conditions
give \(\Phi(a_\eta)\ne0\) for \(\eta\ne0\), so
Proposition~\ref{prop-local-primitive-boundary} proves integral
injectivity when \(r\ge2\). If \(r=1\), the map \(\Phi\) is the
identity. A line with nonzero first jet and trivial restriction
to \(V\) remains nontrivial on \(X\): a line trivial on \(X\)
would equal \(\OO_Z(nV)\), whose restriction is \(L^{-n}\).
The ample bundle \(L\) on the positive-dimensional \(V\) has
infinite order. Thus \(n=0\) and the first jet would vanish. Finally ordinary smooth
plane curves exist in arbitrarily large degrees prime to \(p\)
over the fixed field by Miller's generic hypersurface theorem
\cite[introduction, p.~96]{Miller}; see also Adolphson and
Sperber \cite[\S2]{AS}. Their genera tend to infinity.
\end{proof}

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, gave the elliptic
critical incidence example, the integral exceptional-boundary
calculation, the cubic-line multiplier, the divisorial subgroup of rank
\(\min(3,N-1)\) in dimensions \(N\ge3\), and the proper-product
construction of one higher-codimension class of order \(p\) in
\emph{Grothendieck's local Lefschetz conjectures for algebraic
cycles}, 30 November 2026. Claude Opus 5.5 (Anthropic) at
effort max reviewed that manuscript on 1 December and recomputed
its small-characteristic cubic tests. In \emph{Residue fields,
ordinary restriction and exceptional fibres in the local Lefschetz
problem}, 3 December 2026, GPT-6 Astra (OpenAI), ChatGPT Pro mode,
retained the integral detector and identified explicitly the
whole elliptic point group in the critical example. GPT-6.2 Astra (OpenAI), in Codex, at reasoning
effort max, used an algebraic deformation of an arbitrary
prescribed curve, obtained the unbounded rank and gave the critical correspondence for
an arbitrary curve. The graph and Poincar\'e-bundle arguments
also occur in \emph{Correspondences split plane Jacobians from
the cokernel of ordinary restriction on punctured local schemes}.
Radial retraction by exceptional specialization also occurs in
\emph{Kodaira--Spencer cokernels compute nonradial curve classes
on strictly local cones in characteristic zero} and
\emph{One-cycle groups of local threefolds with finite residue
field are finite, with unbounded ranks in unramified towers}.
The first Picard jet of the varying curve and descent of a
prescribed finite jet from a proper formal model are shared with \emph{Ordinary divisor restriction realizes Verschiebung
and prescribed Jacobian cokernels}. GPT-6.2 Astra (OpenAI), in
Codex, at reasoning effort ultra, observed that the argument for the
critical correspondence also gives its stated range \(r=1\).
No human has checked this paper.
To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.


\begin{thebibliography}{99}
\raggedright
\bibitem{AS} A. Adolphson and S. Sperber, \(A\)-hypergeometric series and the Hasse--Witt matrix of a hypersurface, \S2. \url{https://arxiv.org/abs/1601.05127}.
\bibitem{BdJ} B.~Bhatt and A.~J.~de Jong, Lefschetz for local Picard groups, \emph{Ann. Sci. \'Ec. Norm. Sup\'er.} (4) 47 (2014), 833--849. \url{https://arxiv.org/abs/1302.3189}.
\bibitem{BlochTan} S. Bloch, On the tangent space to Quillen \(K\)-theory, in \emph{Algebraic \(K\)-theory I}, Lecture Notes in Math. 341, Springer, 1973, 205--210.
\bibitem{Braunling} O.~Braunling, Bad intersections and constructive aspects of the Bloch--Quillen formula, \emph{New York J. Math.} 19 (2013), 545--564.
\bibitem{Brion} M.~Brion, Commutative algebraic groups up to isogeny. II, \S3.2.3, equation (3.8). \url{https://arxiv.org/abs/1612.03634}.
\bibitem{EisCanonical} D. Eisenbud, \emph{The geometry of syzygies}, Graduate Texts in Mathematics 229, Springer, 2005, Theorem 9.3, p.~181.
\bibitem{FavalePirola} F. F. Favale and G. P. Pirola, Infinitesimal variation functions for families of smooth varieties, Lemma 1.3. \url{https://arxiv.org/abs/2108.02157}.
\bibitem{Fulton} W. Fulton, \emph{Intersection theory}, 2nd ed., Springer, 1998. \url{https://doi.org/10.1007/978-1-4612-1700-8}.
\bibitem{GO} S. O. Gorchinskiy and D. V. Osipov, Tangent space to Milnor \(K\)-groups of rings, \emph{Proc. Steklov Inst. Math.} 290 (2015), 26--34. \url{https://arxiv.org/abs/1505.03780}.
\bibitem{EGAIII} A. Grothendieck and J. Dieudonn\'e, \'El\'ements de g\'eom\'etrie alg\'ebrique III. \'Etude cohomologique des faisceaux coh\'erents, premi\`ere partie, \emph{Publ. Math. IH\'ES} 11 (1961). \url{https://doi.org/10.1007/BF02684274}.
\bibitem{FGAHilb} A. Grothendieck, Techniques de construction et th\'eor\`emes d'existence en g\'eom\'etrie alg\'ebrique IV. Les sch\'emas de Hilbert, S\'eminaire Bourbaki, expos\'e 221 (1961), 249--276, Corollaire 5.4, p.~271. \url{https://www.numdam.org/item/SB_1960-1961__6__249_0/}.
\bibitem{GrothArchive} A. Grothendieck, Montpellier mathematical archive, cote 14, folios 105--108. \url{https://grothendieck.umontpellier.fr/14.pdf}.
\bibitem{BL_HaconPatakLocal} C. D. Hacon and Z. Patakfalvi, Generic vanishing in characteristic \(p>0\) and the characterization of ordinary abelian varieties, Section 2.3, Lemma 2.3.1 and Proposition 2.3.2, with the dual-isogeny calculation. \url{https://arxiv.org/abs/1310.2996v2}.
\bibitem{HartDeform} R. Hartshorne, \emph{Deformation theory}, Graduate Texts in Mathematics 257, Springer, 2010. \url{https://doi.org/10.1007/978-1-4419-1596-2}.
\bibitem{PB_HuybrechtsLocal} D. Huybrechts, \emph{The geometry of cubic hypersurfaces}, Cambridge Studies in Advanced Mathematics 206, Cambridge University Press, 2023, Chapter 4, Proposition 2.4, p.~178. \url{https://doi.org/10.1017/9781009280020}.
\bibitem{BL_Illusie1972Local} L. Illusie, Cotangent complex and deformations of torsors and group schemes, in \emph{Toposes, algebraic geometry and logic}, Lecture Notes in Math. 274, Springer, 1972, 159--189, Theorem 2.6 and formula (2.7.2), pp.~166--167. \url{https://bibliotheque.imo.universite-paris-saclay.fr/media/filer_public/ce/24/ce243c31-2953-498e-92cb-c8b2e70d207d/i_illusie-64.pdf}. Erratum: \url{https://www.imo.universite-paris-saclay.fr/~luc.illusie/ErrHalifax.pdf}.
\bibitem{PB_JiangLocal} Q. Jiang, On the Chow theory of projectivizations, \emph{J. Inst. Math. Jussieu} 22 (2023), no.~3, 1465--1508, Theorems 2.4 and 2.8(3). \url{https://doi.org/10.1017/S1474748021000451}. \url{https://arxiv.org/abs/1910.06730v2}.
\bibitem{Kerz} M.~Kerz, The Gersten conjecture for Milnor \(K\)-theory, \emph{Invent. Math.} 175 (2009), 1--33.
\bibitem{KollarPic} J. Koll\'ar, Maps between local Picard groups, \emph{Algebraic Geometry} 3 (2016), 461--495. \url{https://doi.org/10.14231/ag-2016-022}.
\bibitem{Miller} L. Miller, \"Uber gew\"ohnliche Hyperfl\"achen. I, \emph{J. Reine Angew. Math.} 282 (1976), 96--113. \url{https://doi.org/10.1515/crll.1976.282.96}.
\bibitem{MilneJ} J.~S.~Milne, Jacobian varieties, in \emph{Arithmetic Geometry}, Springer, 1986, 167--212, \S1 and Lemma 9.5. \url{https://www.jmilne.org/math/xnotes/JVs.pdf}.
\bibitem{Oort} F. Oort, \emph{Commutative group schemes}, Lecture Notes in Math. 15, Springer, 1966, III.17.
\bibitem{PB_RostLocal} M. Rost, Chow groups with coefficients, \emph{Doc. Math.} 1 (1996), 319--393, Section 5, Corollary 6.5, Proposition 8.6, and Section 12. \url{https://doi.org/10.4171/DM/16}.
\bibitem{SerreGroups} J.-P. Serre, \emph{Groupes alg\'ebriques et corps de classes}, Hermann, 1959, Ch.~VII, Ths.~7 and 9. English edition, \emph{Algebraic groups and class fields}, Springer, 1988, pp.~185--188.
\bibitem{Stacks} The Stacks Project Authors, \emph{The Stacks Project}, Tags 01XS, 02TV, 07GC, 088E, 09RF and 0H74. \url{https://stacks.math.columbia.edu}.
\end{thebibliography}
\end{document}